\documentclass[11pt]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{computation}[theorem]{Computation}

\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Cs}{\C^{*}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\m}{\mathfrak{m}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\mldeg}{\operatorname{mldeg}}
\newcommand{\ord}{\operatorname{ord}}

\title[The 511 critical points of the $3\times3\times3$ model]{The 511 critical points of the $3\times3\times3$ no-three-way interaction model}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
For a generic $3\times3\times3$ contingency table, the likelihood of the no-three-way interaction model has $511$ complex critical points, one of which is the maximum likelihood estimate, the limit of iterative proportional fitting. We study all $511$ at once. They can be computed and certified in about a second per table by numerical continuation from the critical points of the uniform table, and numerical monodromy shows that their monodromy group is the full symmetric group, so no algebraic formula of lower degree can single out the estimate. We explain where they come from by following solutions that escape to infinity. A generically scaled model has $2{,}457$ critical points; as the scaling becomes uniform, $511$ of them converge and the others escape in four geometric types. Fixing the interaction decouples the equations into three two-way scaling problems, and the extraneous solutions of the resulting elimination lie on the strata of interactions where scaling solutions escape; the order of vanishing there is an escape count, under a conjecture on the leading coefficients of the slice eliminations that we support by exact computation for $3\times3$ slices. In the smaller formats with two-row slices we prove this picture completely, including a common exponent $KJ^{K-1}-J^K+(J-1)^K$ for the extraneous factors of $2\times J\times K$ tables. We then describe the structure of the $511$. At the uniform table they form nine orbits of the symmetry group, $511=1+2\cdot12+2\cdot27+4\cdot108$, whose entries are roots of polynomials of degree at most three, and the $109$ real critical points are the estimate and one orbit. The level permutations act on the critical points of tables with equal slices, and we prove that the critical points fixed by a permutation with $c$ cycles are those of the $3\times3\times c$ model; under a genericity condition, which we prove for $2\times2$ slices, the critical points then form the virtual representation $\pm\sum_sW(s)(\C^s)^{\otimes K}$ of the symmetric group (with sign $+1$ for $3\times3$ slices and $-1$ for $2\times2$ slices), where the $W(s)$ are the Euler characteristics in the formula for the maximum likelihood degree. Larger formats, including all $5{,}755$ critical points of $3\times3\times4$ tables and $172{,}951$ of $3\times4\times4$ tables, confirm these structures.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a three-way table $n=(n_{ijk})$, the no-three-way interaction model consists of the tables $p_{ijk}=a_{ij}b_{ik}c_{jk}$. The complex critical points of its likelihood are the tables of this form with nonzero entries and with the three two-way margins of $n$ (Birch~\cite{Birch}); for generic $n$ their number is the maximum likelihood degree $\mldeg(I\times J\times K)$, and the maximum likelihood estimate, the limit of iterative proportional fitting, is the unique positive one. For $3\times3\times3$ tables there are $511$ critical points~\cite{SivarajanMLD}. In general, the maximum likelihood degree is an Euler-characteristic integral
\begin{equation}\label{eq:W}
\mldeg(I\times J\times K)=(-1)^{(I-1)(J-1)}\sum_{s}W_{I,J}(s)\,s^K,
\end{equation}
where $W_{I,J}(s)$ is the Euler characteristic of the set of interaction matrices $a$, modulo row and column scaling, for which the two-way scaling problem with interaction $a$ has $\beta(a)=s$ solutions; by Clarke, Ho\c{s}ten, Kushnerchuk, and Oldekop~\cite{CHKO}, $\beta(a)$ is the beta invariant of the matroid of the columns of $[\,\mathrm{Id}_I\mid a\,]$. For formats with a binary variable the maximum likelihood degree is due to Brysiewicz and Maraj~\cite{BM}, after a conjecture of Am\'endola et al.~\cite{AmendolaEtAl} for $2\times2\times K$ tables, and~\eqref{eq:W} recovers their formula. For $3\times3$ interactions, $W(1),\dots,W(6)=1,-9,6,36,-60,26$, and $\mldeg(3\times3\times K)=26\cdot6^K-60\cdot5^K+36\cdot4^K+6\cdot3^K-9\cdot2^K+1$. When one variable is binary, the maximum likelihood estimate is a root of an explicit determinant~\cite{SivarajanBinary}; no formula is known for $3\times3\times3$ tables, where each fitted cell is a root of a polynomial of degree $511$ whose boundary structure is described in~\cite{SivarajanEliminant}.

This paper is about the $511$ critical points of $3\times3\times3$ tables, all at once: how to compute them, where they come from, and what structure they have. Smaller formats, where everything can be proved, show the mechanism behind them, and larger formats test the structure we find.

\subsection*{Results}
\begin{itemize}
\item \emph{Computation} (Section~\ref{sec:compute}). A parameter homotopy~\cite{HC} from the certified critical points of the uniform table finds and certifies all $511$ critical points of a table in about a second, including tables whose entries span many orders of magnitude, and all $5{,}755$ of a $3\times3\times4$ table in seconds. Numerically, the monodromy group of the $511$ is the full symmetric group.
\item \emph{Escape} (Section~\ref{sec:escape-all}). Critical points escape to infinity when a parameter reaches a special value, and this accounts for the extraneous parts of the eliminations we consider, conditionally on Conjecture~\ref{conj:lead} for $3\times3$ slices. For $2\times2\times3$ tables, as a generic scaling of the model becomes uniform, $12=7+5$ solutions split into the $7$ critical points and $5$ that escape exactly where the common odds ratio reaches the stratum $\psi=1$ (Figure~\ref{fig:22K}). Fixing the interaction gives a membership function whose order at any interaction is an escape count (Proposition~\ref{prop:escape}, Figure~\ref{fig:escape}); for slices with two rows this is a theorem with a common exponent for every codimension-one stratum (Theorem~\ref{thm:2J}, Figure~\ref{fig:heat23}). For $3\times3\times3$ tables, $2{,}457=511+1{,}946$, with the escaping solutions in four geometric types~\cite[Computation~7.3]{SivarajanEliminant} (Figure~\ref{fig:seed}), and the escape count holds at every stratum type of $3\times3$ interactions of codimension at most two.
\item \emph{Structure} (Section~\ref{sec:structure}). At the uniform table the $511$ form nine orbits of its symmetry group, described by polynomials of degree at most three, and the $109$ real critical points are the estimate and one orbit (Figure~\ref{fig:orbits}). For tables with equal slices, the critical points fixed by a permutation of the levels with $c$ cycles are those of the $I\times J\times c$ model (Theorem~\ref{thm:fix}), so that, under a genericity condition proved for $2\times2$ slices, the critical points form the virtual representation $(-1)^{(I-1)(J-1)}\sum_sW_{I,J}(s)(\C^s)^{\otimes K}$ of $S_K$ (Corollary~\ref{cor:char}). The $3\times3\times4$ and $3\times4\times4$ models, and the condition itself across formats, confirm this.
\end{itemize}

\section{Computing the critical points}\label{sec:compute}

Fix the gauge by $b_{i1}=c_{j1}=1$ and $b_{1k}=1$, so that the unknowns are $a_{ij}$, $b_{ik}$ ($i,k\ge2$), and $c_{jk}$ ($k\ge2$), and impose the margins $p_{ij+}$, $p_{i+k}$ ($k\ge2$), and $p_{+jk}$ ($j,k\ge2$); this is a square system whose number of unknowns is the dimension of the model. For a table $n$ we write $p_{ijk}=A_{ij}B_{ik}C_{jk}\,a_{ij}b_{ik}c_{jk}$, where $A_{ij}B_{ik}C_{jk}$ is the maximum likelihood estimate, computed by iterative proportional fitting, and treat the margins and $(A,B,C)$ as parameters. The rescaling makes the unknowns of order one at the estimate, which keeps the continuation well conditioned on tables whose entries span many orders of magnitude.

The start set is the set of critical points of the uniform table $n=\one$, when that table is generic, as it is for $3\times3\times3$ and $3\times3\times4$ tables. It is a canonical object: by Computations~\ref{comp:ones} and~\ref{comp:fix} it has a prescribed orbit structure under the symmetries of the table, and the number of critical points fixed by each level permutation $\sigma$ is $\mldeg(I\times J\times c(\sigma))$, as Theorem~\ref{thm:fix} predicts for generic tables with equal slices, so that any method of computing it can be checked independently; we computed it by monodromy~\cite{DHJLLS}. The set is transported once to explicit complex parameters $h_m$, with $j$th coordinate $e^{imj\vartheta}$ for $m=1,2,3$ and the golden angle $\vartheta=\pi(3-\sqrt5)$. The critical points of a table are then obtained by a parameter homotopy from $h_1$~\cite{HC}, and from $h_2$ and $h_3$ if fewer than $\mldeg$ are found, with the results merged. At every step the solutions are certified by interval arithmetic~\cite{BRT}, which proves that they are distinct solutions of the equations; a certified set of $\mldeg$ solutions is complete.

\begin{computation}\label{comp:speed}
The critical points of the uniform table and their transports to $h_1,h_2,h_3$ are certified: $511$ for $3\times3\times3$ and $5{,}755$ for $3\times3\times4$ tables. For tables with integer entries drawn uniformly from $1,\dots,40$, or log-uniformly from $1$ to $10^7$ and rounded, the homotopy from $h_1$ alone gives a certified complete set, which contains the maximum likelihood estimate, in about a second for $3\times3\times3$ tables and ten seconds for $3\times3\times4$ tables (HomotopyContinuation.jl~\cite{HC}, eight threads).
\end{computation}

On special tables the count is smaller. For a $3\times3\times4$ table with entries in $\{1,2,3\}$ the certified set has $5{,}747=5{,}755-8$ critical points, from each of $h_1$, $h_2$, and $h_3$. Under a generic perturbation $n+\varepsilon w$, all $5{,}755$ critical points are certified at $\varepsilon=10^{-2}$, and as $\varepsilon\to0$ exactly eight escape, each with a simple pole and the same valuation vector $-\kappa$: the cells of the $2\times2\times2$ box $\{1,2\}\times\{1,3\}\times\{1,2\}$ tend to infinity and the cells $123$, $223$, $314$, $334$ tend to zero. The vector $\kappa$ is a combination of two-way margins, and the linear form $\kappa\cdot n$ vanishes at the table. Similarly, for another $3\times3\times4$ table with entries in $\{1,2,3\}$ there are $5{,}731=5{,}755-24$ critical points: under a generic perturbation $n+\varepsilon w$, as $\varepsilon\to0$, $24$ critical points escape, eight along each of three linear forms in $n$ that vanish at the table, with the cells of a $2\times2\times2$ box tending to infinity and four further cells tending to zero. This is the escape along the coefficient vector of a boundary form described for $3\times3\times3$ tables in~\cite[Sec.~4]{SivarajanEliminant}.

\begin{computation}\label{comp:monodromy}
The permutations of the $511$ critical points induced by $171$ numerically tracked random loops in the space of $3\times3\times3$ tables generate a group that is primitive, contains an element with a cycle of prime length $q$ satisfying $n/2<q\le n-3$ ($n=511$, so a power of this element is a $q$-cycle), and contains an odd permutation; by Jordan's theorem it is the full symmetric group.
\end{computation}

Consequently, no nonempty proper subset of the critical points is defined over $\Q(n)$, and an algebraic formula for the maximum likelihood estimate must produce all $511$ critical points at once, as a determinant does; among them, the estimate is singled out only by positivity. The Galois group of maximum likelihood estimation, and its computation by numerical monodromy, go back to~\cite{HRSt,HRSo}, where for models of matrices with rank constraints it is a proper subgroup of the symmetric group.

\section{Where the critical points come from: escape}\label{sec:escape-all}

Eliminations of the likelihood equations produce extraneous solutions. In each case below they are accounted for by solutions that escape to infinity as a parameter of the problem reaches a special value: the scaling of the model, the interaction, or the table itself. The parameters at which the number of critical points drops form an Euler discriminant~\cite{TelenWiesmann,FevolaMatsubaraHeo}, and for toric models in which both the coefficients and the exponents vary, which factor of the discriminant vanishes when a critical point escapes is studied in~\cite[Sec.~6]{GoertzSturmfelsTelen}; here we follow the solutions that are lost there and count them. We build up the pattern from the smallest example to the $3\times3\times3$ model.

\subsection{The smallest example}\label{sec:seed}

Iterative proportional fitting started from a positive table $\tau$ in place of the uniform table converges to the unique positive table $p_{ijk}=\tau_{ijk}a_{ij}b_{ik}c_{jk}$ with the margins of $n$. For generic $\tau$ the number of complex solutions of these equations is the degree of the toric variety of the model: $K2^{K-1}$ for $2\times2\times K$ tables~\cite[Prop.~34]{AmendolaEtAl} and $2{,}457$ for $3\times3\times3$ tables~\cite{BM}. The number of solutions drops exactly when $\tau$ lies on the principal $A$-determinant~\cite[Thm.~13]{AmendolaEtAl}, as $\tau=\one$ does. As $\tau$ tends to $\one$, the $\mldeg$ critical points of the uniform model are limits of these solutions, and the others leave the torus; in Computations~\ref{comp:seed22} and~\ref{comp:seed} they escape to infinity.

\begin{computation}\label{comp:seed22}
For a random $2\times2\times3$ table with entries in $1,\dots,40$ and $\tau=\one+s\tau'$ with $\tau'$ generic, the $12$ solutions were followed from $s=1$ to $s=10^{-8}$ (two of the escaping ones only to about $3\cdot10^{-7}$). Seven converge to the $7$ critical points of the uniform model; the other five escape, with entries of order $1/s$ on eight or on all twelve cells, and their common odds ratio $\psi=a_{11}a_{22}/(a_{12}a_{21})$ tends to $1$ (Figure~\ref{fig:22K}).
\end{computation}

\begin{figure}[ht]
\centering\includegraphics[width=0.92\textwidth]{figures/fig_22K.pdf}
\caption{The $12$ solutions for a $2\times2\times3$ table as the seed $\tau=\one+s\tau'$, $\tau'$ generic, tends to $\one$, colored by type as in Figure~\ref{fig:seed}. Left: the geometric mean of the moduli of the $12$ entries, from $s=10^{-1/2}$ to $s=4\cdot10^{-7}$, on logarithmic axes; three solutions escape on the eight cells of two levels of the third variable (slope $-8/12$), two on all twelve cells (slope $-1$), and seven converge, six of them with nearly equal geometric means. Middle: the same at $s=10^{-3}$ (dashed line), with radius the logarithm of the geometric mean (rings at $10^2$, $10^4$, and $10^6$) and angle the argument of the product of the entries; arrows show the motion of the escaping solutions over the next two decades of $s$. Right: the common odds ratio $\psi=a_{11}a_{22}/(a_{12}a_{21})$ at $s=10^{-3}$; the five escaping solutions are exactly those with $\psi\to1$, with $|\psi-1|$ proportional to $s$ (slope $1.00$ on logarithmic axes).}\label{fig:22K}
\end{figure}

The five escaping solutions account for the factor $(\psi-1)^5$ of the $2\times2\times3$ determinant of~\cite{SivarajanBinary}, whose remaining factor has degree $7$; in the language of Section~\ref{sec:escape}, $\psi=1$ is the stratum of $2\times2$ interactions with $\beta=1$, and the escape takes place on it.

\subsection{Fixed interactions}\label{sec:setting}

Normalize the interaction by $a_{1j}=a_{i1}=1$, so that $a$ ranges over the torus $T=(\Cs)^d$, $d=(I-1)(J-1)$, of $I\times J$ matrices modulo row and column scaling. A table $p$ of the model with interaction $a$ has slices $p_{\cdot\cdot k}=\operatorname{diag}(x_k)\,a\,\operatorname{diag}(y_k)$. For a critical point, the slice $p_{\cdot\cdot k}$ has the margins $r_k=(n_{i+k})_i$ and $c_k=(n_{+jk})_j$, so it is a solution of the two-way scaling problem with interaction $a$ and margins $(r_k,c_k)$; call $V_k(a)$ the set of these solutions. For generic margins, $|V_k(a)|=\beta(a)$~\cite{CHKO}; write $D=\binom{I+J-2}{I-1}$ for its value at generic $a$, the beta invariant of the uniform matroid of rank $I$ on $I+J$ elements. Since the slices have the prescribed row and column sums, the remaining margin condition $\sum_kp_{ijk}=n_{ij+}$ needs to be imposed only on the $d$ cells with $i,j\ge2$. We write $\pi(p)\in\C^d$ for the entries of a table in these cells. Thus the critical points are the tuples
\begin{equation}\label{eq:membership}
\bigl(a,\,p_1,\dots,p_K\bigr),\qquad p_k\in V_k(a),\qquad \sum_k\pi(p_k)=\pi(n_{\cdot\cdot+}).
\end{equation}

For $u\in\C^d$ let $C_k(x;u;a)$ be the Chow form of $V_k(a)$: the polynomial in $x$, $u$, and $a$, primitive over $\Q[r_k,c_k]$, with
\[
C_k(x;u;a)=\lambda_k(a)\prod_{p\in V_k(a)}\bigl(x-u\cdot\pi(p)\bigr)
\]
for generic $a$, where $\lambda_k$ is a polynomial in $a$. The composed sum of these forms is
\[
G(x;u;a)=\lambda_1(a)^{D^{K-1}}\cdots\lambda_K(a)^{D^{K-1}}\prod_{(p_1,\dots,p_K)}\Bigl(x-\sum_ku\cdot\pi(p_k)\Bigr),
\]
the product over the $D^K$ choices $p_k\in V_k(a)$. It is a polynomial, obtained from the $C_k$ by iterated resultants ($G=\operatorname{Res}_y\bigl(G_{K-1}(x-y),C_K(y)\bigr)$), and when each $C_k$ is the determinant of a pencil, $G$ is the determinant of their Kronecker sum, as for $2\times2$ slices in~\cite{SivarajanBinary}. The \emph{membership function} is
\[
M(u;a)=G\bigl(u\cdot\pi(n_{\cdot\cdot+});u;a\bigr),
\]
a form of degree $D^K$ in $u$ whose coefficients are polynomials in $a$. Let $\mathfrak M\subseteq\C[a]$ be the ideal generated by these coefficients. By~\eqref{eq:membership}, the interaction of every critical point is a zero of $\mathfrak M$. For generic $n$, every critical point has $\beta(a)=D$, since the tuples~\eqref{eq:membership} with $a$ in a lower stratum form a set of dimension less than $d$, whose image in the space of margins $n_{\cdot\cdot+}$ is not dense. Fibering the critical points over $a$ with fibers of size $\beta(a)^K$ is the source of~\eqref{eq:W}~\cite{SivarajanMLD}.

\subsection{Escaping scaling solutions}\label{sec:escape}

Let $a(\varepsilon)$ be an analytic arc in $T$ with $a(0)=a_0$ along which no $\lambda_k$ vanishes identically. Each $p\in V_k(a(\varepsilon))$ is a Puiseux series in $\varepsilon$; write $q(p)=\max(0,-\operatorname{val}\pi(p))$ for its pole order, where the valuation of a vector is the least valuation of its entries. A solution with $q(p)>0$ \emph{escapes}. Write $m_k=\ord_\varepsilon\lambda_k(a(\varepsilon))$.

\begin{proposition}\label{prop:escape}
For generic $u$ and generic $n$,
\[
\ord_\varepsilon M\bigl(u;a(\varepsilon)\bigr)=D^{K-1}\sum_km_k-\sum_{(p_1,\dots,p_K)}q\Bigl(\sum_kp_k\Bigr).
\]
If the leading terms of the escaping solutions never cancel in a sum, $q(\sum_kp_k)=\max_kq(p_k)$; if moreover every escaping solution has a simple pole and $j_k$ solutions of slice $k$ escape, the sum equals $\prod_kD-\prod_k(D-j_k)$. Moreover $m_k-\sum_{p\in V_k}q(p)\ge0$, with equality exactly when not all coefficients of $C_k(x;u;a(\varepsilon))$ vanish at $\varepsilon=0$.
\end{proposition}

\begin{proof}
The first formula is the order of the product defining $G$ at $x=u\cdot\pi(n_{\cdot\cdot+})$: a choice whose solutions all stay finite contributes a factor $u\cdot\pi(n_{\cdot\cdot+}-\sum_kp_k)$ that is nonzero at $\varepsilon=0$ for generic $n$, and any other choice contributes the order of the pole of $u\cdot\pi(\sum_kp_k)$, which for generic $u$ is $q(\sum_kp_k)$. In $\prod_p(x-u\cdot\pi(p))$ the least valuation of a coefficient is $-\sum_pq(p)$, attained by the coefficient of $x^{\#\{p:\,q(p)=0\}}$, so the coefficients of $C_k$ have least valuation $m_k-\sum_pq(p)$, which is nonnegative because $C_k$ is a polynomial.
\end{proof}

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figures/fig_escape.pdf}
\caption{The six solutions of the scaling problem of one $3\times3$ slice, the building block of the $3\times3\times3$ model, as the interaction tends to a point $a_0$ of each of four strata (named as in Figure~\ref{fig:heat333}) along $a_0+\varepsilon v$, $v$ a fixed complex direction, from $\varepsilon=10^{-1/2}$ to $10^{-6}$, for the margins $r=(17,23,29)$ and $c=(21,25,23)$. Top: the geometric mean of the moduli of the nine entries, on logarithmic axes, colored by the cells on which a solution escapes, as for the types of Figure~\ref{fig:seed}: a $2\times2$ block with one cell tending to zero (slope $-1/3$), a $2\times3$ block (slope $-2/3$), or all nine cells (slope $-1$); solutions of the same type can have nearly equal geometric means. Exactly $6-\beta(a_0)$ solutions escape, each along a simple pole. Bottom: the same at $\varepsilon=10^{-3}$ (dashed lines), with radius the logarithm of the geometric mean (rings at $10^2$, $10^4$, and $10^6$) and angle the argument of the product of the entries; arrows show the motion of the escaping solutions over the next two decades of $\varepsilon$.}\label{fig:escape}
\end{figure}

Proposition~\ref{prop:escape} reduces the orders of $M$ to the leading coefficients $\lambda_k$ and the escaping solutions; Figure~\ref{fig:escape} shows the escaping solutions of one $3\times3$ slice at four strata. For a set $S$ of rows and a set of columns of equal size $|S|\ge2$, let $\mu_S=\det a_S$ be the corresponding minor of the normalized interaction; for $3\times3$ interactions there are ten, the nine minors of size two and $\det a$. On the hypersurface $\mu_S=0$ the matroid of $[\,\mathrm{Id}_I\mid a\,]$ acquires a dependent set and $\beta$ drops.

\begin{conjecture}\label{conj:lead}
For generic margins, up to a unit of $\C[T]$, $\lambda_k(a)=\prod_S\mu_S$, the product over all minors of size at least two. At a generic point of each hypersurface $\mu_S=0$ exactly one solution of each slice escapes, along a simple pole, and for generic margins the leading terms of escaping solutions of different slices do not cancel in a sum.
\end{conjecture}

For $I=2$ the conjecture holds (Theorem~\ref{thm:2J}); for $2\times2$ interactions the only minor is $\psi-1$, $\psi=a_{22}$, and this case is part of the analysis of the $2\times2\times K$ determinant in~\cite[Sec.~3]{SivarajanBinary}.

\begin{computation}\label{comp:lead}
For $3\times3$ slices with random integer margins, along random lines in $T$ the leading coefficient of $C_k$, computed exactly modulo a prime of size about $2^{30}$ by elimination with \texttt{msolve}~\cite{msolve}, is a constant multiple of the product of the ten minors, of degree $12$; at points of each of the nine minors of size two and of $\det a=0$, one solution escapes with a simple pole.
\end{computation}

\begin{corollary}\label{cor:codim1}
Assume Conjecture~\ref{conj:lead}. Along a generic arc through a generic point of $\mu_S=0$, the membership function vanishes to order
\[
e_K=KD^{K-1}-\bigl(D^K-(D-1)^K\bigr).
\]
\end{corollary}

\begin{proof}
Here $m_k=1$ and $j_k=1$ for every $k$, there are no cancellations, and the choices with an escaping solution number $D^K-(D-1)^K$; apply Proposition~\ref{prop:escape}.
\end{proof}

For $2\times2\times K$ tables, $e_K=K2^{K-1}-2^K+1$ is the exponent of $\psi-1$ in~\cite[Sec.~3]{SivarajanBinary}; for $2\times3\times K$ and $3\times3\times K$ tables it is $K\,3^{K-1}-3^K+2^K$ and $K\,6^{K-1}-6^K+5^K$. We expect that $\prod_S\mu_S^{e_K}$ is the greatest common divisor of the coefficients of $M$, so that the \emph{core}
\[
\widehat M(u;a)=M(u;a)\Big/\prod_S\mu_S^{e_K}=\prod_S\mu_S^{D^K-(D-1)^K}\prod_{(p_1,\dots,p_K)}u\cdot\pi\Bigl(n_{\cdot\cdot+}-\sum_kp_k\Bigr)
\]
is the membership function normalized to clear exactly the poles of the escaping solutions; the equality holds up to a unit of $\C[T]$, since $\lambda_k$ is defined only up to a unit. Its order at deeper strata is again an escape count. For $a_0\in T$ let $m(a_0)=\sum_S\ord_{a_0}\mu_S$ be the order of $\prod_S\mu_S$ at $a_0$.

\begin{proposition}\label{prop:core}
Assume Conjecture~\ref{conj:lead}, and assume that along a generic arc through $a_0$, exactly $D-\beta(a_0)$ solutions of each slice escape, each with a simple pole and with no cancellations. Then
\[
\ord_{a_0}\widehat M=m(a_0)\bigl(D^K-(D-1)^K\bigr)-\bigl(D^K-\beta(a_0)^K\bigr).
\]
For $K\ge2$ this is zero if $\beta(a_0)=D-1$ and $m(a_0)=1$, and positive whenever $\beta(a_0)\le D-2$. In particular, a stratum with $\beta\le D-2$ lies in the zero set of the coefficients of $\widehat M$ if these hypotheses hold at its generic points.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:escape} with $m_k=m(a_0)$ and $j_k=D-\beta(a_0)$, $\ord M=KD^{K-1}m(a_0)-(D^K-\beta(a_0)^K)$; subtract $m(a_0)e_K$. Since $t\mapsto(t+1)^K-t^K$ is increasing, $D^K-\beta^K=\sum_{t=\beta}^{D-1}((t+1)^K-t^K)\le(D-\beta)(D^K-(D-1)^K)$, with equality only if $D-\beta\le1$, and $m(a_0)\ge D-\beta(a_0)$ by the last part of Proposition~\ref{prop:escape}.
\end{proof}

The difference $c(a_0)=m(a_0)-(D-\beta(a_0))$ is the order to which the slice Chow forms vanish identically at $a_0$.

\subsection{Slices with two rows}\label{sec:2J}

For $I=2$ write the normalized interaction as $a=\bigl(\begin{smallmatrix}1&1&\cdots&1\\a_1&a_2&\cdots&a_J\end{smallmatrix}\bigr)$ with $a_1=1$, so that $T=(\Cs)^{J-1}$, $D=J$, and the minors are the differences $a_l-a_{l'}$, $l<l'$. A point $a\in T$ determines the partition $\Pi(a)$ of the columns into blocks of equal $a_j$, and $\beta(a)=|\Pi(a)|$~\cite{CHKO}.

\begin{lemma}\label{lem:2Jslice}
Let $r_1,r_2,c_1,\dots,c_J$ be the margins of a slice, all nonzero, and set
\[
f(t)=\sum_{j=1}^Jc_j\,t\,a_j\prod_{l\neq j}(1+ta_l)-r_2\prod_{l=1}^J(1+ta_l).
\]
The solutions of the scaling problem are $P_{1j}=c_j/(1+ta_j)$, $P_{2j}=c_jta_j/(1+ta_j)$ for the roots $t$ of $f$ with $1+ta_j\neq0$ for all $j$. The polynomial $f$ has degree $J$ with leading coefficient $r_1a_1\cdots a_J$, and $f(0)=-r_2$. For a block $B$ of $\Pi(a)$ with common value $\alpha_B$, $(1+t\alpha_B)^{|B|-1}$ divides $f$, and the other $|\Pi(a)|$ roots of $f$ are the values of $t$ for the scaling problem with the columns of each block merged.
\end{lemma}

\begin{proof}
A solution is $P_{ij}=x_ia_{ij}y_j$; the column sums give $y_j=c_j/(x_1+x_2a_j)$, and with $t=x_2/x_1$ the entries are as stated, so the second row sum is $r_2$ exactly when $f(t)=0$, and the first row sum then follows from $r_1+r_2=\sum_jc_j$. The leading coefficient is $a_1\cdots a_J(\sum_jc_j-r_2)$. Every term of $f$ contains $\prod_{l\in B}(1+ta_l)$ except those with $j\in B$, which contain it with one factor removed; this gives the divisibility, and dividing by $(1+t\alpha_B)^{|B|-1}$ for every block leaves the polynomial $f$ of the merged problem, with margins $\sum_{j\in B}c_j$.
\end{proof}

In particular, $f(-1/a_j)=-c_j\prod_{l\neq j}(1-a_l/a_j)$, so the roots of $f$ give exactly $J$ solutions when the $a_j$ are distinct and the margins are generic, and a solution can tend to infinity only as $a$ approaches a point where two columns coincide.

\begin{lemma}\label{lem:2Jescape}
Let $a_0\in T$, let $a(\varepsilon)=a_0+\varepsilon\delta$ with $\delta$ generic, and let the margins be generic. For each block $B$ of $\Pi(a_0)$ with $|B|=b$, exactly $b-1$ solutions of the slice escape as $\varepsilon\to0$, each with a simple pole, and their leading terms are supported on the cells $(i,j)$, $j\in B$. The other $|\Pi(a_0)|$ solutions tend to the solutions of the merged problem. Leading terms of escaping solutions of different slices do not cancel in any sum, and for $b=2$ the leading term of the escaping solution in the cell $(2,j)$ is $\pm(c_l+c_m)\alpha_B/\bigl((\delta_m-\delta_l)\varepsilon\bigr)$, where $B=\{l,m\}$.
\end{lemma}

\begin{proof}
Write $t_0=-1/\alpha_B$ and $t=t_0+\varepsilon\tau$. For $j\in B$, $1+ta_j=\varepsilon\alpha_B(\tau-w_j)+O(\varepsilon^2)$ with $w_j=\delta_j/\alpha_B^2$, while $1+ta_l$ is bounded away from $0$ for $l\notin B$. Hence
\[
\varepsilon\Bigl(\sum_jc_j\frac{ta_j}{1+ta_j}-r_2\Bigr)=-\frac1{\alpha_B}\sum_{j\in B}\frac{c_j}{\tau-w_j}+O(\varepsilon).
\]
The rational function $\sum_{j\in B}c_j/(\tau-w_j)$ has numerator of degree $b-1$ with leading coefficient $\sum_{j\in B}c_j$, and for generic margins and generic $\delta$ its $b-1$ roots $\tau_i$ are simple and different from the $w_j$. By the implicit function theorem each $\tau_i$ continues to a root $t=t_0+\varepsilon\tau_i+O(\varepsilon^2)$ of $f$, at which $1+ta_j$ has order exactly one for $j\in B$, so $P_{2j}=c_jta_j/(1+ta_j)$ and $P_{1j}=c_j-P_{2j}$ have simple poles with leading coefficient $\mp c_j/(\alpha_B(\tau_i-w_j)\varepsilon)$, and the other entries stay finite. Over all blocks this accounts for $J-|\Pi(a_0)|$ roots, and since the leading coefficient of $f$ does not vanish, the remaining $|\Pi(a_0)|$ roots stay finite and tend to the roots of the merged problem, which are not equal to any $t_0$ by the remark after Lemma~\ref{lem:2Jslice}. The equation for the $\tau_i$ is homogeneous in the margins of the slice, so multiplying the margins of slice $k$ by a scalar $\rho_k$ leaves the $\tau_i$ unchanged and multiplies its escaping leading terms by $\rho_k$; for generic margins no sum of nonzero leading terms over a set of slices vanishes. For $b=2$, $\tau=(c_lw_m+c_mw_l)/(c_l+c_m)$ gives the stated leading term.
\end{proof}

\begin{theorem}\label{thm:2J}
Let $I=2$.
\begin{enumerate}
\item For generic margins, the leading coefficient of the Chow form of a slice is $\lambda=\prod_{l<l'}(a_l-a_{l'})$, up to a unit of $\C[T]$.
\item Let $a_0\in T$ have blocks of sizes $b_1,\dots,b_\beta$, let $m(a_0)=\sum_i\binom{b_i}2$, and let $n$ be generic. For generic $u$,
\[
\ord_{a_0}M(u;\cdot)=KJ^{K-1}m(a_0)-\bigl(J^K-\beta^K\bigr).
\]
\item Let $n$ be generic and $K\ge2$. The polynomial $M(u;\cdot)$ is divisible by $\prod_{l<l'}(a_l-a_{l'})^{e_K}$ exactly, with $e_K=KJ^{K-1}-J^K+(J-1)^K$, and for $J\ge3$ this product is the greatest common divisor of the coefficients of $M$, up to a unit. The common zeros in $T$ of the coefficients of the core $\widehat M$ are the interactions of the critical points and the points with $\beta(a)\le J-2$; at a generic point $a_0$ of each stratum with $\beta\le J-2$,
\[
\ord_{a_0}\widehat M=m(a_0)\bigl(J^K-(J-1)^K\bigr)-\bigl(J^K-\beta^K\bigr)>0\qquad(K\ge2).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The coefficients of $\prod_p(x-u\cdot\pi(p))$ are symmetric functions of the values $u\cdot\pi(p)$ at the roots of $f$, whose leading coefficient does not vanish on $T$; by Lemma~\ref{lem:2Jslice} they are regular on the complement in $T$ of the hypersurfaces $a_l=a_{l'}$. At a generic point of $a_l=a_{l'}$ exactly one solution escapes, with a simple pole (Lemma~\ref{lem:2Jescape} with $b=2$), so the coefficients have at most simple poles there, and the coefficient of $x^{J-1}$, $-\sum_pu\cdot\pi(p)$, has a simple pole for generic $u$. Since $T$ is smooth and the hypersurfaces are irreducible, $\prod_{l<l'}(a_l-a_{l'})$ is the least polynomial clearing the poles, up to a unit.

(2) Along a generic line through $a_0$, $\lambda$ vanishes to order $m(a_0)$ in every slice, $J-\beta$ solutions of each slice escape with simple poles, and there are no cancellations (Lemma~\ref{lem:2Jescape}); the number of choices with an escaping solution is $J^K-\beta^K$. Proposition~\ref{prop:escape} gives the order, which is the order of the polynomial $M(u;\cdot)$ at $a_0$.

(3) At a generic point of $a_l=a_{l'}$, (2) gives order $KJ^{K-1}-J^K+(J-1)^K=e_K$, so $(a_l-a_{l'})^{e_K}$ exactly divides $M(u;\cdot)$ for generic $u$. For $J\ge3$, $\dim T\ge2$, and no other hypersurface is contained in the common zero set of the coefficients of $\widehat M$: on the open stratum $\lambda\neq0$, and $\widehat M(\cdot;a)\equiv0$ exactly when some choice of solutions has $\sum_k\pi(p_k)=\pi(n_{\cdot\cdot+})$, that is, at the interactions of the critical points, a finite set for generic $n$. At a point $a_0$ with one block $\{l,m\}$ of size two and the others of size one, the value of $\widehat M(u;a_0)$ is the product of the factors $u\cdot\pi(n_{\cdot\cdot+}-\sum_kp_k)$ over the choices of finite limits, which are solutions of the merged problems, and of the leading coefficients of the escaping choices. The latter are nonzero for every such $a_0$, because by Lemma~\ref{lem:2Jescape} they are multiples of $\sum_{k\in\mathcal A}(c_{lk}+c_{mk})$ over nonempty sets $\mathcal A$ of slices, and the former vanish only if $\pi(n_{\cdot\cdot+})$ lies in the image of a map from a variety of dimension $\dim T-1$, which does not happen for generic $n$. Finally, for fixed generic $n$ the hypotheses of (2) hold at generic points of each stratum with $\beta\le J-2$, where the order is the stated difference, positive by Proposition~\ref{prop:core}; since the zero set is closed, it contains these strata.
\end{proof}

\begin{computation}\label{comp:2J}
For $2\times4$ slices ($K=2,3$) and $2\times5$ slices ($K=2$), along random lines through points of every type of stratum and random tables, the exact orders of $M$ modulo a prime agree with Theorem~\ref{thm:2J}(2); for example, at $a=\one$ the order is $33$ and $225$ for $2\times4\times2$ and $2\times4\times3$, and $76$ for $2\times5\times2$.
\end{computation}

Figure~\ref{fig:heat23} shows the orders of Theorem~\ref{thm:2J} at every type of point for $2\times3\times3$ and $2\times4\times3$ tables.

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figures/fig_orders2J.pdf}
\caption{Where the membership function $M$ of $2\times3\times3$ and $2\times4\times3$ tables and its core $\widehat M$ vanish, and to what order: one row per type of point of the space of $2\times J$ interactions, drawn as the unit vectors $e_1,e_2$ (hollow) and the columns of $a$ (filled) on the projective line, with equal columns ringed. Here $K=3$, $\beta$ is the number of distinct columns, and $m=\sum\binom b2$ over the blocks of equal columns is the order of $\prod_{l<l'}(a_l-a_{l'})$. At the strata the orders are those of Theorem~\ref{thm:2J}(2) and~(3); at the interaction of a critical point both vanish to order one, since for generic $n$ the critical points are nondegenerate solutions of~\eqref{eq:membership}. The coefficients of the core vanish simultaneously exactly at the interactions of the critical points and on the strata with $\beta\le J-2$.}\label{fig:heat23}
\end{figure}

\subsection{\texorpdfstring{$2\times3\times K$}{2x3xK} tables}\label{sec:23K}

For $2\times3$ interactions, $D=3$, and we write $a=(a_1,a_2)\in(\Cs)^2$ for the two free entries, called $a_2,a_3$ in Section~\ref{sec:2J}. The strata are the open set $\beta=3$, the three lines $a_1=1$, $a_2=1$, $a_1=a_2$ minus the point $(1,1)$, where $\beta=2$, and the rank-one interaction $(1,1)$, where $\beta=1$; their Euler characteristics $2$, $-3$, and $1$ are the weights $W_{2,3}$ in~\eqref{eq:W}, and $\mldeg(2\times3\times K)=2\cdot3^K-3\cdot2^K+1$. With $u=(1,s)$, the membership function is a polynomial of degree $3^K$ in $s$.

\begin{computation}\label{comp:23ideal}
For $K=1,2,3$ (two random tables with entries in $1,\dots,30$) and $K=4$ (one table), the coefficients of $M$ in $s$ were computed as polynomials in $(a_1,a_2)$ modulo $p=2^{30}-35$, by evaluating the composed sum on a grid and interpolating; their degree in each of $a_1,a_2$ is $12$, $54$, and $216$ for $K=2,3,4$. Their greatest common divisor (the content) is shown below, and the common zeros of the coefficients of $\widehat M$, with multiplicity, were counted with \texttt{msolve}:
\begin{center}
\begin{tabular}{ccccc}
\toprule
$K$ & content & zeros in $(\Cs)^2$ & off the lines & multiplicity at $(1,1)$\\
\midrule
1 & $1$ & 2 & 1 & 1\\
2 & $\bigl((a_1-1)(a_2-1)(a_2-a_1)\bigr)^{1}$ & 35 & 7 & 28\\
3 & $\bigl((a_1-1)(a_2-1)(a_2-a_1)\bigr)^{8}$ & 532 & 31 & 501\\
4 & $\bigl((a_1-1)(a_2-1)(a_2-a_1)\bigr)^{43}$ & 6{,}820 & 115 & 6{,}705\\
\bottomrule
\end{tabular}
\end{center}
The content and the location of the zeros are those of Theorem~\ref{thm:2J}(3): the zeros of the core off the three lines are the $\mldeg(2\times3\times K)$ interactions of the critical points, the core has no zeros on the lines other than $(1,1)$, and the restriction of the core to each line vanishes at $(1,1)$ to order exactly $\mldeg(2\times3\times K)$.
\end{computation}

At $(1,1)$ all three minors vanish to order one, so $m=3$, two solutions of each slice escape, and Theorem~\ref{thm:2J} gives
\[
o_K=\ord_{(1,1)}\widehat M=3\bigl(3^K-2^K\bigr)-\bigl(3^K-1\bigr)=2\cdot3^K-3\cdot2^K+1=\mldeg(2\times3\times K),
\]
which in this format coincides with the maximum likelihood degree. The local structure of the ideal at this point is as simple as its order allows. Let $\m$ be the maximal ideal of $(1,1)$ and $V_K$ the span of the forms of degree $o_K$ in $(a_1-1,a_2-1)$ that are initial forms of the $3^K+1$ coefficients of $\widehat M$.

\begin{computation}\label{comp:local}
For $K=2,3,4$, the least order at $(1,1)$ of the coefficients of $\widehat M$ is $o_K=7,31,115$, $\dim V_K=8$, $27$, and $81$, and the parts of degree $o_K+1$ of the ideal span all forms of degree $o_K+1$, so that the localized ideal is $V_K+\m^{o_K+1}$ by Nakayama's lemma. Its colength $o_K(o_K+1)/2+(o_K+1-\dim V_K)$ is $28$, $501$, and $6{,}705$, the multiplicities in Computation~\ref{comp:23ideal}.
\end{computation}

\begin{conjecture}\label{conj:23local}
For every $K$, the localization of the ideal of coefficients of $\widehat M$ at $(1,1)$ is $V_K+\m^{o_K+1}$ with $\dim V_K=\min(o_K+1,3^K)$. Consequently, the multiplicity of $(1,1)$ is
\[
\frac{o_K(o_K+1)}2+\max\bigl(0,\,o_K+1-3^K\bigr),\qquad o_K=2\cdot3^K-3\cdot2^K+1,
\]
and the zeros of the coefficients of $\widehat M$ in $(\Cs)^2$ number $\mldeg(2\times3\times K)$ plus this multiplicity.
\end{conjecture}

The conjecture gives $1$, $28$, $501$, $6{,}705$ for $K=1,\dots,4$, in agreement with Computation~\ref{comp:23ideal}. The bound $3^K$ is the number of coefficients of $\widehat M$ less one: for $K=3,4$ exactly one linear combination of the coefficients has order greater than $o_K$.

\subsection{The \texorpdfstring{$3\times3\times3$}{3x3x3} model}\label{sec:333escape}

Both kinds of escape occur for the $511$. Under a change of seed, the escaping solutions are described in~\cite[Computation~7.3]{SivarajanEliminant}:

\begin{computation}\label{comp:seed}
For a random $3\times3\times3$ table with entries in $1,\dots,40$ and $\tau=\one+s\tau'$ with $\tau'$ generic and complex, the $2{,}457$ solutions were followed from $s=1$ toward $s=10^{-8}$: the $511$ that converge to the critical points of the uniform model all the way, and the escaping ones until they were lost, between $10^{-4}$ and $10^{-8}$. The other $1{,}946$ escape, and their valuation vectors, the slopes of $\log|p_{ijk}|$ against $\log s$, are of four types (Figure~\ref{fig:seed}):
\begin{enumerate}
\item $324$ \emph{differences}, in which the cells of a box $R\times C\times L$ with $|R|=|C|=|L|=2$ tend to infinity and the two cells of one of $R^c\times C^c\times L$, $R^c\times C\times L^c$, $R\times C^c\times L^c$ tend to zero ($27\cdot3=81$ configurations);
\item $324$ \emph{boxes} $B_{223}$, in which the twelve cells of a box with sides $2,2,3$ tend to infinity ($27$ configurations);
\item $1{,}080$ \emph{slabs}, in which the eighteen cells of two levels of one variable tend to infinity ($9$ configurations);
\item $218$ of type \emph{total}, in which all $27$ cells tend to infinity.
\end{enumerate}
The numbers are consistent with $4$, $12$, and $120$ escaping solutions for each configuration of the first three types; for the boxes, each of the $27$ configurations carries exactly $12$.
\end{computation}

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figures/fig_seed.pdf}
\caption{Where the $2{,}457$ solutions of a $3\times3\times3$ table go as the seed $\tau=\one+s\tau'$ tends to $\one$, colored by type. Top left: the geometric mean of the moduli of the $27$ entries, median and $5$--$95\%$ range over each type, from $s=1$ to $s=10^{-4}$, on logarithmic axes; a type in which $m_+$ cells tend to infinity and $m_-$ to zero has slope $-(m_+-m_-)/27$. Top right: the same at $s=10^{-3}$ (dashed line), with radius the logarithm of the geometric mean and angle the argument of the product of the entries. Bottom: the numbers of each type, in $81$, $27$, $9$, and $1$ configurations for the four escape types; above each escape type, the table as its three slices $i=1,2,3$, as in Figure~\ref{fig:orbits}, with the cells that tend to infinity (in the color of the type) and to zero (dark gray) for one solution of that type.}\label{fig:seed}
\end{figure}

For a fixed interaction, the strata of $3\times3$ interactions are given by collinear triples among the six points $e_1,e_2,e_3,c_1,c_2,c_3$ of the projective plane, the unit vectors and the columns of $a$, and the escape count of Proposition~\ref{prop:escape} holds at every type of codimension at most two and at $a=\one$:

\begin{computation}\label{comp:33}
For $3\times3\times K$ tables we took a rational point $a_0$ of each type of stratum below, a random line $a_0+\varepsilon v$, random integer tables with entries in $1,\dots,30$, and a random $u$, and computed $\ord_\varepsilon M$ exactly modulo a prime of size about $2^{30}$: the slice Chow forms by elimination with \texttt{msolve}, with the Newton polygon giving the pole orders, and $M$ by evaluating the composed sum at random points of $\F_p$ and interpolating.
\begin{center}
\begin{tabular}{lcccccc}
\toprule
stratum & $\beta$ & $m$ & $c$ & poles & $\ord M$ ($K=2$, $3$) & $\ord\widehat M$ ($K=2$, $3$)\\
\midrule
$e_1,c_1,c_2$ collinear & 5 & 1 & 0 & 1 & 1, 17 & 0, 0\\
$c_1,c_2,c_3$ collinear & 5 & 1 & 0 & 1 & 1, 17 & 0, 0\\
$e_1,c_1,c_2$ and $e_2,c_1,c_3$ collinear & 4 & 2 & 0 & 2 & 4, 64 & 2, 30\\
$e_1,c_1,c_2,c_3$ collinear & 3 & 4 & 1 & 3 & 21, 243 & 17, 175\\
$c_2=c_3$ & 3 & 4 & 1 & 3 & 21, 243 & 17, 175\\
$a=\one$ & 1 & 11 & 6 & 5 & 97, -- & 86, --\\
\bottomrule
\end{tabular}
\end{center}
Here ``poles'' is the number of escaping solutions per slice, all with simple poles, and $\ord\widehat M=\ord M-m\,e_K$. The order $c$ was read off from the slice Chow forms restricted to the line and made primitive in $\varepsilon$, whose degree in $\varepsilon$ is $12-c$ while $\prod_S\mu_S$ has degree $12$. In every case the computed order of $M$ equals $KD^{K-1}m-(D^K-\beta^K)$ with $D=6$, as Proposition~\ref{prop:escape} requires. At the rank-one interaction $a=\one$, all ten minors vanish, $\det a$ to order two; there the exact computation was done for $K=2$ only. The two strata with $\beta=3$ and $c=1$ are the configurations with a line containing four of the six points and with two coinciding columns. For $K=3$ and the table of Appendix~A of~\cite{SivarajanEliminant}, we computed $M$ in floating point from the six solutions of each slice, with $\lambda_k=\prod_S\mu_S$, along rays into one point of each of the six types. At the smallest distances reached ($10^{-5.6}$ to $10^{-3.75}$), the local slopes of $\log|M|$ and $\log|\widehat M|$ are $17$, $17$, $64$, $243$, $243$, $973$ and $0$, $0$, $30$, $175$, $175$, $786$, respectively (in the order of the table), matching the values given by Proposition~\ref{prop:escape} (with $m$, $\beta$, and the poles of the table) to within $0.01$ ($0.03$ at $a=\one$).
\end{computation}

Figure~\ref{fig:heat333} summarizes where the membership function of $3\times3\times3$ tables and its core vanish: $M$ vanishes on every stratum, to an order that grows as $\beta$ drops; the core no longer vanishes on the minor hypersurfaces but still vanishes on the strata with $\beta\le D-2$ (Proposition~\ref{prop:core}) and, to order one, at the interactions of the critical points.

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figures/fig_orders333.pdf}
\caption{Where the membership function $M$ of $3\times3\times3$ tables and its core $\widehat M$ vanish, and to what order: one row for the interaction of a critical point, for each type of point of codimension at most two of the space of $3\times3$ interactions, and for $a=\one$, drawn as the configuration of the unit vectors $e_1,e_2,e_3$ (hollow) and the columns $c_1,c_2,c_3$ of $a$ (filled) in the projective plane, with the lines through collinear triples; coinciding columns are ringed. Here $K=3$, $D=6$, $\beta$ is the beta invariant of the matroid of $[\,\mathrm{Id}\mid a\,]$, and $m$ is the order of $\prod_S\mu_S$. At the minor hypersurfaces and the deeper strata the orders are $KD^{K-1}m-(D^K-\beta^K)$ for $M$ and smaller by $e_3m=17m$ for the core (Propositions~\ref{prop:escape} and~\ref{prop:core}, conditionally on Conjecture~\ref{conj:lead} and the hypotheses of Proposition~\ref{prop:core}; Computation~\ref{comp:33}); at the interaction of a critical point both vanish to order one, since for generic $n$ the critical points are nondegenerate solutions of~\eqref{eq:membership}.}\label{fig:heat333}
\end{figure}

\section{The structure of the critical points}\label{sec:structure}

\subsection{The uniform table}\label{sec:uniform}
At the uniform table $n=\one$ the full symmetry group, of order $1{,}296$ for $3\times3\times3$ tables (level permutations on each variable and permutations of the variables), acts on the critical points.

\begin{computation}\label{comp:ones}
At $n=\one$, the $511$ critical points of the $3\times3\times3$ model are distinct and form nine orbits,
\[
511=1+2\cdot12+2\cdot27+4\cdot108.
\]
Identifying the cells with the affine space $\F_3^3$ and writing $d(x,y)$ for the Hamming distance, the orbits are as follows (Figure~\ref{fig:orbits}).
\begin{enumerate}
\item In the two orbits of size $12$, $p_x=1+w$ on an affine plane $\{x:\alpha\cdot x=c\}$ with all $\alpha_t\neq0$ and $p_x=1-w/2$ off it, where $w=-1\pm\sqrt3\,i$, so that the value on the plane is a root of $u^2+3$. Such a plane meets every line parallel to an axis in one point, so $p-\one$ has zero two-way margins; there are $4\cdot3=12$ of them.
\item In the two orbits of size $27$, $p_x=1+w(-1/2)^{d(x,x_0)}$ for a cell $x_0$, where $w=\pm2\sqrt2\,i$, so that $p_{x_0}$ is a root of $u^2-2u+9$. Equivalently, $p-\one=w\,v_1\otimes v_2\otimes v_3$ with $v_t=\tfrac32e_{x_{0,t}}-\tfrac12\one$, which again has zero two-way margins.
\item Three orbits of size $108$ are attached to a line $\{P,Q,R\}$ of $\F_3^3$ whose direction has no zero coordinate, with a distinguished point $P$: the entry at $P$ is a root of $u^3+15u^2-9u+9$ (one orbit for each root), and every other entry depends only on the distances of its cell to $P$ and to $\{Q,R\}$. There are $36$ such lines, so $108=36\cdot3$.
\item In the fourth orbit of size $108$, one level of one variable is distinguished, and in each slice of that variable the entries are constant along the lines of one direction with no zero coordinate (the wrapped diagonals); on the distinguished slice these three lines carry the three roots $r_1,r_2,r_3$ of $u^3-3u^2+9u-9$, and on the other two slices the same lines carry $(3-r_t)/2$. This gives $3\cdot3\cdot2\cdot6=108$ tables, and the orbit is closed under complex conjugation.
\end{enumerate}
The $109$ real critical points are the maximum likelihood estimate and the orbit of size $108$ through the real root of $u^3+15u^2-9u+9$.
\end{computation}

\begin{figure}[p]
\centering\includegraphics[width=0.81\textwidth]{figures/fig_families.pdf}
\caption{The $511$ critical points of the uniform $3\times3\times3$ table, by family (Computation~\ref{comp:ones}). Left: a representative as its three slices $i=1,2,3$ (rows $j$, columns $k$), with cells colored by their role, the number and size of the orbits, and the polynomial satisfied by the entry singled out in Computation~\ref{comp:ones} (the entry on the plane, at the center cell, at $P$, and on the distinguished slice); $w$ is the constant of Computation~\ref{comp:ones}, $w=-1\pm\sqrt3\,i$ for the Latin planes and $w=\pm2\sqrt2\,i$ for the Hamming shells. Right, for the eight nontrivial orbits: the entry $p_{111}$ of the critical points of the family in the complex plane, at $n=\one$ (open circles) and at a table near $\one$ with entries $e^{0.3\,g_{ijk}}$, $g_{ijk}$ independent standard normal, scaled to mean one (dots), joined by the paths of a homotopy between the two tables and colored by the role of the cell $111$.}\label{fig:orbits}
\end{figure}

The orbit decompositions can also be obtained without solving the full system: the critical points fixed by a subgroup $H$ of the symmetry group are the critical points of the likelihood restricted to the $H$-invariant tables of the model, a finite union of translates of a subtorus (the orbits of size $12$ lie in a translate other than the subtorus itself), on each of which their number for generic data is a signed Euler characteristic~\cite{Huh}, and the orbit counts follow by M\"obius inversion over the conjugacy classes of subgroups that are stabilizers. Since $\one$ is special data, we counted the fixed critical points at $n=\one$ directly, modulo a prime with \texttt{msolve}; for $3\times3\times3$ and $3\times3\times4$ this reproduces Computation~\ref{comp:ones}.

\begin{computation}\label{comp:real}
For each of three $3\times3\times3$ tables with integer entries drawn uniformly from $1,\dots,40$, exactly $109$ critical points are real: the maximum likelihood estimate and $108$ critical points with exactly seven negative entries and Morse index $6$ for the negative log-likelihood, that is, $X\operatorname{diag}(p)X^{\mathsf T}$ has six negative eigenvalues, where $X$ is the design matrix of the model (the estimate has index $0$). The sign patterns of the $108$ are the same for the three tables and form one orbit under the symmetries of the table, with representative negative cells $111,122,133,212,221,313,331$. For $3\times3\times2$ tables of the same kind the maximum likelihood estimate is the only real critical point.
\end{computation}

\subsection{Level symmetry}\label{sec:symmetry}

The symmetric group $S_K$ acts on tables by permuting the levels of the third variable, and maps the critical points for $n$ to those for the permuted table. Let $\sigma\in S_K$ have cycles $\gamma_1,\dots,\gamma_c$ of lengths $\ell_1,\dots,\ell_c$, and let $n$ be invariant under $\sigma$. The \emph{merged table} is the $I\times J\times c$ table
\[
\bar n_{ij\gamma}=\sum_{k\in\gamma}n_{ijk}=\ell_\gamma\,n_{ijk_\gamma},
\]
where $k_\gamma$ is any level in $\gamma$.

\begin{theorem}\label{thm:fix}
The map $q\mapsto p$, $p_{ijk}=q_{ij\gamma}/\ell_\gamma$ for $k\in\gamma$, is a bijection from the critical points of the $I\times J\times c$ model for $\bar n$ to the critical points of the $I\times J\times K$ model for $n$ that are fixed by $\sigma$. In particular, for generic $\sigma$-invariant $n$ the number of critical points fixed by $\sigma$ is $\mldeg(I\times J\times c(\sigma))$.
\end{theorem}

\begin{proof}
If $q_{ij\gamma}=a_{ij}b'_{i\gamma}c'_{j\gamma}$, then $p_{ijk}=a_{ij}(b'_{i\gamma}/\ell_\gamma)c'_{j\gamma}$ lies in the model and is fixed by $\sigma$; conversely, if $p$ lies in the model and is fixed by $\sigma$, then $q_{ij\gamma}=\ell_\gamma p_{ijk_\gamma}$ lies in the $I\times J\times c$ model, and the two maps are inverse. The entries of $p$ are nonzero exactly when those of $q$ are. For the margins, $p_{ij+}=\sum_\gamma\ell_\gamma p_{ijk_\gamma}=q_{ij+}$ and $n_{ij+}=\bar n_{ij+}$; for $k\in\gamma$, $p_{i+k}=q_{i+\gamma}/\ell_\gamma$ and $n_{i+k}=\bar n_{i+\gamma}/\ell_\gamma$, and likewise for $p_{+jk}$. So $p$ has the margins of $n$ exactly when $q$ has those of $\bar n$. As $n$ ranges over the $\sigma$-invariant tables, $\bar n$ ranges over all $I\times J\times c$ tables.
\end{proof}

To have all of $S_K$ act, take $n$ with equal slices, $n_{ijk}=n^0_{ij}$. Then the merged table of $\sigma$ has slices $\ell_\gamma n^0$, which are proportional, and the count in Theorem~\ref{thm:fix} needs this special data to be generic.

\begin{conjecture}\label{conj:proportional}
For all positive integers $\ell_1,\dots,\ell_c$ and generic $n^0\in\C^{I\times J}$, the $I\times J\times c$ table with slices $\ell_\gamma n^0$ has $\mldeg(I\times J\times c)$ distinct critical points.
\end{conjecture}

\begin{proposition}\label{prop:22prop}
Conjecture~\ref{conj:proportional} holds for $I=J=2$.
\end{proposition}

\begin{proof}
Write the table $n^0$ as $\bigl(\begin{smallmatrix}\nu&r-\nu\\c-\nu&r'-c+\nu\end{smallmatrix}\bigr)$ and $L=\sum_\gamma\ell_\gamma$. In the notation of~\cite[Sec.~3]{SivarajanBinary}, with $T=\one$, a critical point is determined by the common odds ratio $\psi$ and the entries $P_{11\gamma}$, which are roots of $q_\gamma(x;\psi)=u x^2+v x+w$ with $u=1-\psi$, $v=r'-c+\psi(r+c)$, $w=-\psi rc$ scaled by $\ell_\gamma$: since $q$ is homogeneous in $x$ and the margins, $P_{11\gamma}=\ell_\gamma\xi$ for a root $\xi$ of $q(\,\cdot\,;\psi)$ for the margins of $n^0$, and the remaining condition is $\sum_\gamma P_{11\gamma}=L\nu$. Let $C=\{(\psi,\xi):q(\xi;\psi)=0\}$, a double cover of the $\psi$-line with deck involution $\iota$ exchanging the two roots, and for $0\le\omega\le L$ let
\[
h_\omega=\omega\,\xi+(L-\omega)\,\iota(\xi)-L\nu,
\]
a rational function on $C$. A critical point is a pair $(\mathcal A,z)$, with $\mathcal A$ the set of $\gamma$ for which $P_{11\gamma}=\ell_\gamma\xi$ and $z=(\psi,\xi)$ a zero of $h_{\ell(\mathcal A)}$, $\ell(\mathcal A)=\sum_{\gamma\in\mathcal A}\ell_\gamma$; the pairs $(\mathcal A,z)$ and $(\mathcal A^c,\iota z)$ give the same table, and this identification is free away from the ramification points of $C$, which are excluded below. As $\psi\to\infty$ both roots stay finite, and as $\psi\to1$ one root has a simple pole and the other stays finite. Hence $h_\omega$ has one simple pole on the normalization of $C$ if $\omega\in\{0,L\}$ and two if $0<\omega<L$, so it has one or two zeros, counted with multiplicity. The number of pairs is $2(2^c-2)+2$, and the number of critical points, counted with multiplicity, is $2^c-1=\mldeg(2\times2\times c)$. Finally, $h_\omega=g_\omega-L\nu$ with $g_\omega$ independent of $\nu$ when generic margins $r,r',c$ are fixed, so for all but finitely many $\nu$ the zeros of every $h_\omega$ are simple, avoid the finitely many points of $C$ over $\psi\in\{0,1,\infty\}$ (over $\psi=\infty$ the roots are $r$ and $c$, which give a table with a zero entry) and the ramification points, and the resulting tables are distinct.
\end{proof}

The conjecture fails for special $n^0$. For example, for $n^0=\one$ and $3\times4$ slices, the $3\times4\times3$ table with slices $\ell_\gamma n^0$, $\ell=(2,1,1)$, has $5{,}467<5{,}755=\mldeg(3\times4\times3)$ critical points.

\begin{corollary}\label{cor:char}
Assume Conjecture~\ref{conj:proportional}, and let $n$ have equal generic slices. As a representation of $S_K$, the permutation representation on the critical points has character $\sigma\mapsto\mldeg(I\times J\times c(\sigma))$, that of the virtual representation
\[
(-1)^{(I-1)(J-1)}\sum_sW_{I,J}(s)\,(\C^s)^{\otimes K},
\]
with $S_K$ permuting the tensor factors. Consequently:
\begin{enumerate}
\item the irreducible representation of $S_K$ indexed by a partition $\lambda$ of $K$ occurs with multiplicity $(-1)^{(I-1)(J-1)}\sum_sW_{I,J}(s)\,s_\lambda(1^s)$, where $s_\lambda(1^s)$ is the number of semistandard tableaux of shape $\lambda$ with entries at most $s$;
\item the number of $S_K$-orbits of critical points is $(-1)^{(I-1)(J-1)}\sum_sW_{I,J}(s)\binom{s+K-1}{K}$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:fix} and Conjecture~\ref{conj:proportional}, $\sigma$ fixes
\[
\mldeg(I\times J\times c(\sigma))=(-1)^{(I-1)(J-1)}\sum_sW(s)s^{c(\sigma)}
\]
critical points, and $s^{c(\sigma)}$ is the trace of $\sigma$ on $(\C^s)^{\otimes K}$. By Schur--Weyl duality, $(\C^s)^{\otimes K}$ contains the irreducible representation $\lambda$ with multiplicity $s_\lambda(1^s)$; for $\lambda=(K)$ this is $\dim\operatorname{Sym}^K\C^s=\binom{s+K-1}K$, and the number of orbits of a permutation representation is the multiplicity of the trivial representation.
\end{proof}

Since the multiplicities in Corollary~\ref{cor:char} must be nonnegative integers, the corollary constrains the weights. For $3\times3$ interactions, the multiplicity of the sign representation is $\sum_sW(s)\binom sK$, which is $1,15,70,126,96,26$ for $K=1,\dots,6$ and $0$ for $K\ge7$, and the number of orbits is
\[
\frac{K\,(13K^4+45K^3-35K^2+15K+22)}{60}=1,\ 16,\ 101,\ 382,\ 1{,}081,\ \dots
\]

\begin{proposition}\label{prop:orbits2J}
For $2\times J$ interactions, $(-1)^{J-1}\sum_sW_{2,J}(s)\binom{s+K-1}{K}=K^{J-1}$.
\end{proposition}

\begin{proof}
For $I=2$ the weights are $W_{2,J}(s)=(-1)^{s-1}(s-1)!\,S(J,s)$, with Stirling numbers of the second kind; this is the form the formula of Brysiewicz and Maraj~\cite{BM} takes in~\eqref{eq:W}~\cite{SivarajanMLD}. Write $O_J$ for the left side. Using $\sum_JS(J,s)z^J/J!=(e^z-1)^s/s!$ and $\binom{s+K-1}{K}/s=\binom{s+K-1}{K-1}/K$,
\[
\sum_{J\ge1}O_J\frac{(-z)^J}{J!}=\sum_{s\ge1}\binom{s+K-1}{K}\frac{(1-e^z)^s}{s}=\frac1K\Bigl(\bigl(e^{z}\bigr)^{-K}-1\Bigr)=\sum_{J\ge1}K^{J-1}\frac{(-z)^J}{J!}.\qedhere
\]
\end{proof}

By Proposition~\ref{prop:22prop}, Corollary~\ref{cor:char} holds unconditionally for $2\times2\times K$ tables: the $2^K-1$ critical points for equal generic slices form the representation $(\C^2)^{\otimes K}-\C$ of $S_K$ and fall into $K$ orbits.

\subsection{Larger formats}\label{sec:larger}

The orbit decomposition at the uniform table and the character of Corollary~\ref{cor:char} are not special to $3\times3\times3$ tables.

\begin{computation}\label{comp:ones334}
At the uniform table, the $5{,}755$ critical points of the $3\times3\times4$ model are distinct and form $22$ orbits under its symmetry group of order $1{,}728$,
\[
5{,}755=1+3\cdot36+48+54+2\cdot72+3\cdot144+3\cdot216+6\cdot432+2\cdot864,
\]
and $1{,}225$ of them are real.
\end{computation}

\begin{computation}\label{comp:fix}
For $3\times3\times3$ and $3\times3\times4$ tables with all entries $1$, the complete sets of $511$ and $5{,}755$ critical points (Computations~\ref{comp:ones} and~\ref{comp:ones334}) have, for $\sigma$ in each conjugacy class of $S_3$ and $S_4$, exactly $\mldeg(3\times3\times c(\sigma))$ fixed points: $511,31,1$ and $5{,}755,511,31,31,1$.
\end{computation}

\begin{computation}\label{comp:344}
For a $3\times4\times4$ table with four equal slices, given by a random $3\times4$ table with real entries drawn uniformly from $[1,41)$, all $172{,}951=\mldeg(3\times4\times4)$ critical points were computed and are distinct. The numbers fixed by a transposition, a product of two transpositions, a $3$-cycle, and a $4$-cycle of the levels are $5{,}755$, $115$, $115$, and $1$, which are $\mldeg(3\times4\times c)$ for $c=3,2,2,1$, as Theorem~\ref{thm:fix} predicts; the critical points form $8{,}698$ orbits of $S_4$, the number given by Corollary~\ref{cor:char}(2) with the weights $W_{3,4}$ of~\cite{SivarajanMLD}.
\end{computation}

\begin{computation}\label{comp:prop}
For two random choices of $n^0$ with real entries drawn uniformly from $[1,40]$ and each of the cycle types $\ell$ listed, all $\mldeg(I\times J\times c)$ critical points of the table with slices $\ell_\gamma n^0$ are found and distinct: $2\times2$ slices with $\ell=(1,1,1)$, $(2,1,1)$, $(3,2,1)$; $3\times3$ slices with $\ell=(1,1)$, $(2,1)$, $(3,1)$, $(1,1,1)$, $(2,1,1)$, $(3,2,1)$, $(1,1,1,1)$, $(2,1,1,1)$; $2\times3$ slices with $\ell=(1,1,1,1)$, $(2,1,1,1)$, $(3,2,1,1)$; $2\times4$ slices with $\ell=(1,1,1)$, $(2,1,1)$, $(3,2,1)$; and $3\times4$ slices with $\ell=(1,1,1)$, $(2,1,1)$.
\end{computation}

\begin{computation}\label{comp:schurweyl}
For all eight formats $2\times J$ ($J\le6$), $3\times3$, $3\times4$, and $3\times5$ with the weights of~\cite{SivarajanMLD}, and all partitions $\lambda$ of $K\le10$, the multiplicities in Corollary~\ref{cor:char}(1) are nonnegative integers.
\end{computation}

The escape count of Section~\ref{sec:escape-all} is not special to $3\times3\times3$ tables either. For $3\times4$ interactions, $D=10$, there are $22$ minors of size at least two, and $e_4=4\cdot10^3-10^4+9^4=561$.

\begin{computation}\label{comp:344strata}
For a random $3\times4\times4$ table with entries in $1,\dots,30$, at one rational point of each of the ten types of point of the space of $3\times4$ interactions shown in Figure~\ref{fig:orders344} and at the interaction of the estimate, the ten solutions of each slice were computed numerically along a ray. At each type exactly $D-\beta$ solutions of every slice escape, each with a simple pole. When $M$ is computed from these solutions with $\lambda_k=\prod_S\mu_S$, the local slopes of $\log|M|$ and $\log|\widehat M|$ at the smallest distances reached ($10^{-6}$ to $10^{-3.6}$) agree with $KD^{K-1}m-(D^K-\beta^K)$ and with this minus $561m$ (the orders of Propositions~\ref{prop:escape} and~\ref{prop:core}) to within $0.2$ for the orders up to $2{,}096$ and to within $1.5$ (a relative error of $1.1\cdot10^{-4}$) for the larger ones; at the estimate, both are $1$. Given this choice of $\lambda_k$, the slopes test the remaining hypotheses of Propositions~\ref{prop:escape} and~\ref{prop:core}.
\end{computation}

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figures/fig_orders344.pdf}
\caption{The orders of vanishing of the membership function $M$ of $3\times4\times4$ tables and of its core $\widehat M$ at ten types of point (one row each) of the space of $3\times4$ interactions, drawn as in Figure~\ref{fig:heat333} with four columns $c_1,\dots,c_4$; $\beta$ is the beta invariant and $m$ the order of the product of the $22$ minors. At the strata the orders are $KD^{K-1}m-(D^K-\beta^K)$ and $561m$ less, with $D=10$ and $K=4$, conditionally on the first part of Conjecture~\ref{conj:lead} ($\lambda_k=\prod_S\mu_S$), which has not been tested for $3\times4$ slices, and on the hypotheses of Proposition~\ref{prop:core}, which Computation~\ref{comp:344strata} supports numerically; at the interaction of a critical point both vanish to order one, as in Figure~\ref{fig:heat333}.}\label{fig:orders344}
\end{figure}

\section{Outlook}\label{sec:outlook}

The $511$ critical points of $3\times3\times3$ tables are organized by the strata of the interaction: as an $S_3$-set they look like the virtual sum $\sum_sW(s)(\C^s)^{\otimes3}$ over the strata, and in the membership function the open stratum carries the critical points and, conditionally on Conjecture~\ref{conj:lead} and in agreement with Computations~\ref{comp:lead} and~\ref{comp:33}, the codimension-one strata carry extraneous factors of exponent $e_3=17$ and the deeper strata are embedded extraneous components whose orders count escaping solutions. A formula for the maximum likelihood estimate would eliminate the interaction from the membership function; we expect it to be assembled from the slice pencils on $(\C^6)^{\otimes3}$, with the strata of lower $\beta$ contributing the extraneous parts described here.

\section*{Acknowledgments}
The author expresses gratitude for the contributions of Claude Opus 5.5.

\end{document}